\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=158mm,textheight=238mm,centering,headsep=13pt]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{19,61,94}
\usepackage[unicode,colorlinks,allcolors=inkblue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A conditional disproof of Erd\H{o}s\textquoteright s conjecture on the multiplicity of k\unichar{963}(k) (Erd\H{o}s problem 1060)},
 pdfauthor={Brian Yu},pdfsubject={Multiplicity of k times the sum of its divisors},
 pdfkeywords={Erdos problem 1060, sum of divisors, Bateman-Horn conjecture, multiplicity},
 pdfcreator={},pdfproducer={}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\llim}{\mathcal{L}}

\DeclareMathOperator{\lcm}{lcm}
\allowdisplaybreaks[1]
\begin{document}
\title[The multiplicity of $k\sigma(k)$]{A conditional disproof of Erd\H{o}s's conjecture\\ on the multiplicity of $k\sigma(k)$ (Erd\H{o}s problem 1060)}
\author{Brian Yu}
\date{25 December 2026}
\begin{abstract}
Let $f(n)$ count the positive integers $k$ with $k\sigma(k)=n$, where $\sigma$
is the sum of divisors. Assuming the lower bound predicted by Bateman--Horn
for one explicit family of sixty polynomials, we prove that
$\limsup_{n\to\infty,\,f(n)>0}\log f(n)\log\log n/\log n\ge(\log 2)/248$.
This would disprove both bounds in Erd\H{o}s problem 1060. The construction
gives two inputs whose images have the same fixed ratio at every successful
parameter. Choosing the first input at half the parameters produces a large
set of equal images. The same hypothesis yields $\gg N^{1/124}/(\log N)^{120}$
primitive pairs of distinct inputs up to $N$. The main multiplicity
implication, including admissibility, is formalized in Lean. The
prime-counting hypothesis remains open.
\end{abstract}
\maketitle

\section{The two bounds}

Write $H(k)=k\sigma(k)$ and $f(n)=\#\{k\ge1:H(k)=n\}$. Erd\H{o}s
problem 1060 \cite{EP,Guy} asks whether
\begin{equation}\label{eq:question}
 f(n)\le\exp\!\left(o\!\left(\frac{\log n}{\log\log n}\right)\right)
 \quad\text{and, more strongly, whether}\quad f(n)\ll(\log n)^C
\end{equation}
for some constant $C$. All logarithms are natural. Put
\[
 \llim=\limsup_{\substack{n\to\infty\\ f(n)>0}}
          \frac{\log f(n)\log\log n}{\log n}.
\]
Call a family of distinct polynomials in $\Z[s]$ \emph{admissible} if each is
irreducible over $\Q$ with positive degree and positive leading coefficient,
and no prime divides their product at every integer.
For such a family $\mathcal P$, let $g(X)$ count the integers $1\le s\le X$
at which every member of $\mathcal P$ is prime.

\begin{theorem}\label{thm:main}
There is an explicit admissible family of sixty polynomials of degrees at
most eight with the following properties.
\begin{enumerate}
\item If $g(X)\gg X/(\log X)^{60}$ for all sufficiently large $X$, then
$\llim\ge(\log 2)/248$.
\item If $g(X)\ge X^\eta$ for arbitrarily large $X$, for some fixed $\eta>0$,
then $\llim\ge\eta(\log 2)/248$.
\item If $g(X)$ is unbounded, then so is $f(n)$.
\end{enumerate}
\end{theorem}

The first hypothesis is the lower bound in the Bateman--Horn prediction
for this single family \cite{BH,survey}. Either of the first two conclusions
contradicts both estimates in \eqref{eq:question}. The last conclusion is
compatible with both. In particular, mere infinitude of simultaneous prime
values would leave the growth question open.

M\k{a}kowski's construction \cite[Remark 4.2]{Kominers} gives unbounded
multiplicity assuming infinitely many Mersenne primes. An earlier use of
Bateman--Horn \cite{cycles} bounds the cost of encoding cycles in a graph
associated with $H$. To count actual preimages we cancel all parameter-dependent
factors in a ratio of two images. Lopez \cite{Lopez} gives $\llim\le 0.249$.

\section{A fixed ratio gives many equal images}

Since $H$ is multiplicative, if
$H(U_s)/H(V_s)=H(U_t)/H(V_t)$ and $\gcd(U_sV_s,U_tV_t)=1$, then
\[
 H(U_s V_t)=H(V_s U_t).
\]
The common ratio can be different from one. With more parameters we
can use every subset of a given size.

\begin{lemma}\label{lem:count}
Let $P_1,\ldots,P_r$ be pairwise distinct integer polynomials of
positive degree and positive leading coefficient. Let $a_i,b_i$ be
nonnegative integers with $a_i\ne b_i$ for at least one $i$. Put
\[
 U_s=\prod_i P_i(s)^{a_i},\qquad V_s=\prod_i P_i(s)^{b_i},\qquad
 D=\max\left\{\sum_i a_i\deg P_i,\sum_i b_i\deg P_i\right\}.
\]
Suppose $H(U_s)/H(V_s)=\rho$ is fixed whenever all $P_i(s)$ are
distinct primes. If $g(X)\ge X^\eta$ for arbitrarily large $X$, with
$\eta>0$, then $\llim\ge\eta(\log 2)/(2D)$. Infinitely many successful
parameters suffice for unbounded $f$.
\end{lemma}

\begin{proof}
Delete a fixed initial interval so that each polynomial is strictly
increasing and the values at any one parameter are pairwise distinct.
This is possible since each difference $P_i-P_j$ for $i\ne j$ has
finitely many roots. Choose a successful $s$, then delete all $t$ for
which $P_i(s)=P_j(t)$ for some $i,j$. Each ordered pair excludes at most
one $t$, so at most $r^2$ parameters are deleted, including $s$. Iterating
gives a set $S$ of size $m\ge(g(X)-O(1))/r^2$ with disjoint prime supports.

Put $d=\lfloor m/2\rfloor$. For each $d$-element subset $T\subseteq S$ let
\[
 k_T=\prod_{s\in T} U_s\prod_{s\in S\setminus T}V_s.
 \qquad\text{Then}\qquad
 H(k_T)=\rho^d\prod_{s\in S}H(V_s)=:n .
\]
An index with $a_i\ne b_i$ recovers membership of every $s$ in $T$ from
the exponent of $P_i(s)$ in $k_T$. Hence
\begin{equation}\label{eq:many}
 n\ge f(n)\ge\binom{m}{d}\ge\frac{2^m}{m+1},
\end{equation}
where the first inequality follows from $k\mid H(k)$. This already proves
the assertion on unboundedness.

For a prime $p$, $H(p^j)=p^j(1+p+\cdots+p^j)\le(j+1)p^{2j}$.
Consequently each chosen image is at most a constant times $X^{2D}$.
Along a sequence with $g(X)\ge X^\eta$ we therefore have
\[
 \log n\le m(2D\log X+O(1)),\qquad
 \log\log n\ge \log m-O(1)\ge\eta\log X-O(1),
\]
the second estimate following from \eqref{eq:many}. Since
$\log f(n)\ge m\log2-\log(m+1)$, the claimed lower bound follows.
\end{proof}

\section{Producing the constant ratio}

Here is the cancellation that guides the construction. Suppose $F$ is a
quadratic, $\Delta>0$, and $\lambda-\mu=\Delta$ with $\mu>0$. Whenever
$P=F/\lambda$ and $Q=(F+\Delta)/\mu$ are primes, the equality
$F+\lambda=F+\Delta+\mu$ gives
\begin{equation}\label{eq:shift}
 \frac{H(P)}{H(Q)}
 =\frac{\mu^2}{\lambda^2}\frac{F}{F+\Delta}.
\end{equation}
We will obtain a product of sixteen quadratics with exponents $\pm1$. Changing
one constant in the construction translates \emph{all sixteen} by the
same $\Delta$, so \eqref{eq:shift} can remove them one at a time.

\subsection{One block}
Let $w$ be an integer and put $t=2w$. Use either $L=L_0=47288$ or
$L=L_1=110648$. Define
\[
 x=\frac{t^2+t+L}{2},\quad y=\frac{t^2-t+L}{2},\quad
 E(X)=X^2-X+1,\quad G(X)=X^4+X^3+X^2+X+1 .
\]
The first eight prime candidates, in order, are
\begin{equation}\label{eq:eight}
 x,\quad y,\quad v=\frac{E(x)+1}{2},\quad
 \frac{G(x)}{11},\quad\frac{G(y)}{11},\quad
 u=E(x),\quad j=\frac{E(x)+3}{L-4},\quad z=\frac{E(y)}{L-1}.
\end{equation}
For each row of the following table, take $p=x,y$ in that order. Set
$e=1,-1$ respectively, and take $d=d_p$ from the row.
\[
\begin{array}{rrrr}
\toprule
 a & b & d_x & d_y\\
\midrule
 1 &1&326&254\\
 -2&3&243&397\\
 3 &4&186&66\\
\bottomrule
\end{array}
\qquad\qquad
\begin{aligned}
 R(X)&=X^2+aX+b,\\
 c&=\frac{d^4+(4L-1+4a)d^2+4a^2-16b}{16}.
\end{aligned}
\]
Each $c$ is a positive integer. The six further candidates are $R(p)/c$.
Products indexed by $(R,p)$ run over these six choices, with $c$ taking
its corresponding value. Form
\[
 A_L=x^5y^5 v\,\frac{G(x)}{11}\frac{G(y)}{11},
 \qquad B_L=x^4y^4 u j z\prod_{R,p}\frac{R(p)}{c}.
\]
Define the first four members of a list $F_{L,1},\ldots,F_{L,16}$ by
\[
 2(x+1),\qquad 2(y+1),\qquad 2(x+t+1),\qquad 2(y-t+1).
\]
For each of the six choices above, append the two quadratics
\begin{equation}\label{eq:factors}
 t^2+(e+hd)t+L+a+(d^2+hed)/2,\qquad h=-1,+1
\end{equation}
in that order. Their product is $4(R(p)+c)$, as is seen by writing them as
$2p+a+d^2/2\pm d(t+e/2)$ and using $2p=t^2+et+L$.

\begin{lemma}\label{lem:block}
Write $\epsilon_1=\epsilon_2=1$ and $\epsilon_i=-1$ for $3\le i\le16$.
When the fourteen candidates in the block are distinct primes,
\begin{equation}\label{eq:block}
 \frac{H(A_L)}{H(B_L)}
  = C_L^2 \prod_{i=1}^{16} F_{L,i}^{\epsilon_i},
 \qquad C_L=\frac{(L-4)(L-1)}{2\cdot 11^2}\prod_{R,p}2c .
\end{equation}
\end{lemma}

\begin{proof}
For $p=x,y$ the two adjacent powers contribute
\[
 \frac{H(p^5)}{H(p^4)}
 =\frac{p(p+1)(p^2+p+1)E(p)}{G(p)} .
\]
The identities $u+1=2v$, $v+1=(L-4)j/2$ and
\[
 j+1=\frac{y(x+t+1)}{L-4},\qquad z+1=\frac{x(y-t+1)}{L-1}
\]
give
\[
 \frac{xy E(x)E(y)H(v)}{H(u)H(j)H(z)}
 =\frac{(L-4)^2(L-1)^2}{4(x+t+1)(y-t+1)} .
\]
Multiplying by $(x+1)(y+1)$ accounts for the first four quadratics.
For the remaining terms use
\[
 \frac{H(G(p)/11)}{G(p)}
  =\frac{G(p)+11}{11^2}
  =\frac{(p^2-2p+3)(p^2+3p+4)}{11^2}.
\]
This accounts for all three $R(p)$, including $p^2+p+1$ from the
adjacent powers. The contribution of each numerator is
$R(p)/H(R(p)/c)=c^2/(R(p)+c)$. By \eqref{eq:factors} this is $(2c)^2$
divided by the two corresponding quadratics, proving \eqref{eq:block}.
\end{proof}

\subsection{Pairing the blocks}
Put $\Delta=L_1-L_0=63360$. Each $F_{L,i}$ has coefficient one on $L$,
so $F_{L_1,i}=F_{L_0,i}+\Delta$. Take the integers $\lambda_i$ from
Table~\ref{tab:lambda} and put $\mu_i=\lambda_i-\Delta>0$. The last
thirty-two prime candidates, ordered in pairs, are
\[
 P_i=F_{L_0,i}/\lambda_i,\qquad Q_i=F_{L_1,i}/\mu_i
 \qquad(1\le i\le16).
\]
Set
\begin{equation}\label{eq:uv}
 U=A_{L_0} B_{L_1} Q_1 Q_2\prod_{i=3}^{16}P_i,\qquad
 V=B_{L_0} A_{L_1} P_1 P_2\prod_{i=3}^{16}Q_i.
\end{equation}
If all sixty candidates are distinct primes, dividing the two instances
of \eqref{eq:block} and applying \eqref{eq:shift} gives
\begin{equation}\label{eq:rho}
 \frac{H(U)}{H(V)}=
 \left(\frac{C_{L_0}}{C_{L_1}}
       \prod_{i=1}^{16}(\lambda_i/\mu_i)^{\epsilon_i}\right)^2.
\end{equation}
This is independent of $w$. The base $x$ for $L_0$ has exponents five and four.
The degrees of $A_L,B_L$ in $w$ are $40,52$ respectively, and the last
sixteen factors on each side have degree two. Thus $U$ and $V$ both have
degree $40+52+32=124$.

\begin{table}[ht]
\centering
\caption{Denominators in \eqref{eq:shift}. The column $b_i$ gives the
coefficient of $t$ in $F_{L,i}$ as a check on the ordering.}\label{tab:lambda}
\smallskip
\small
\begin{tabular}{@{}rrr@{\hspace{1.6em}}rrr@{}}
\toprule
$i$&$b_i$&$\lambda_i$&$i$&$b_i$&$\lambda_i$\\
\midrule
1&$1$&\texttt{7374909860} & 9&$-242$&\texttt{451505522047374859853943}\\
2&$-1$&\texttt{1597960} & 10&$244$&\texttt{6939936}\\
3&$3$&\texttt{14984845798288960} & 11&$-398$&\texttt{212623009726919}\\
4&$-3$&\texttt{1056494390449660} & 12&$396$&\texttt{26927203987728}\\
5&$-325$&\texttt{7891316493053200231982942} & 13&$-185$&\texttt{91148041259628626773826}\\
6&$327$&\texttt{321027845688060} & 14&$187$&\texttt{110336}\\
7&$-255$&\texttt{230272480137008832492} & 15&$-67$&\texttt{397147502904028909216}\\
8&$253$&\texttt{7774070} & 16&$65$&\texttt{739046354}\\
\bottomrule
\end{tabular}
\end{table}

\section{One admissible progression}\label{sec:local}

View the sixty expressions as $N_i(w)/D_i$ in the order given above,
first the $L_0$ block, then the $L_1$ block, then $P_1,Q_1,\ldots,P_{16},Q_{16}$.
Use the displayed denominators without reducing fractions, so that
$x=2w^2+w+L/2$ and $y=2w^2-w+L/2$ have denominator one. In particular
$N_i\in\Z[w]$. Put
\[
 M=184!\,\lcm(D_1,\ldots,D_{60})^2,\qquad
 \mathcal P_i(s)=\frac{N_i(w_0+Ms)}{D_i}
 \quad(1\le i\le60),
\]
where $w_0$ is given in the appendix. We use $\mathcal P=\{\mathcal P_i\}$.

\begin{proposition}\label{prop:local}
The family $\mathcal P$ is admissible. It has $36$ members of degree two,
$20$ of degree four, and $4$ of degree eight.
\end{proposition}

\begin{proof}
Let $h_i$ be the positive gcd of the coefficients of $N_i$, and
$n_i=N_i/h_i$. The finite checks, with data and a reproduction procedure
in the appendix, are as follows.
\begin{enumerate}
\item The $n_i$ are distinct with positive leading coefficients, and
$h_i\mid D_i$. Each $n_i$ has an irreducible reduction of the same degree.
\item For every $i$,
\begin{equation}\label{eq:units}
 D_i\mid N_i(w_0),\qquad \gcd\bigl(N_i(w_0)/D_i,M\bigr)=1 .
\end{equation}
\end{enumerate}
The first check gives irreducibility over $\Q$ by Gauss's lemma.
The distinct primitive parts rule out proportional pairs. Both properties
survive the invertible affine substitution. The degree counts follow by
inspection and give total degree $184$.

Every nonconstant coefficient of $\mathcal P_i$ is an integer multiple of
$M/D_i$. By \eqref{eq:units} the constant term is integral too. For a prime
$\ell\mid M$, the choice $s=0$ gives a unit in every row.
For $\ell\nmid M$, all $D_i$ and $h_i$ are units modulo $\ell$. Thus the
product of the $\mathcal P_i$ is nonzero as a polynomial modulo $\ell$, since
each $n_i$ is primitive and the affine substitution remains invertible.
Its degree is at most $184<\ell$, so some residue avoids all its roots.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:count} to the polynomials of
Proposition~\ref{prop:local} and the exponents of \eqref{eq:uv}.
Equation~\eqref{eq:rho} supplies the fixed ratio, and $D=124$.
This proves the second and third assertions. The first hypothesis
implies the second for every $\eta\in(0,1)$. Let $\eta$ tend to one.
\end{proof}

\section{Primitive pairs}

Moser asked whether there are infinitely many primitive solutions of
$H(a)=H(b)$ \cite[B11]{Guy}. Following \cite[Example 7]{NP}, call a pair $a\ne b$ with $H(a)=H(b)$
\emph{primitive} if $H(a/r)\ne H(b/r)$ for every common divisor $r>1$.

\begin{corollary}\label{cor:primitive}
Suppose there are infinitely many simultaneous prime values of $\mathcal P$.
For every positive even $m$ and every $Y$ there is a single target $n$
with at least $\tfrac12\binom{m}{m/2}$ unordered primitive pairs of
preimages. Every prime dividing either input of any pair exceeds $Y$.
\end{corollary}

\begin{proof}
Choose $m$ parameters as in Lemma~\ref{lem:count}, making every prime
sufficiently large and greater than $Y$. Pair $k_T$ with $k_{S\setminus T}$
for each $T$ of size $m/2$. The only bases in both inputs
are the $x,y$ in each block. Each has exponents five and four in some
order, and for each such base $p$ the number $g_p=G(p)/11$ is a prime
candidate. All these $g_p$ are distinct.

If $r>1$ divides both inputs, let $p$ be its largest prime factor,
and let $j$ be the exponent of $p$ in $r$. Orient the pair so the exponents
at $p$ are $5,4$. On dividing both inputs by $r$, the factors $p^j$
cancel from the ratio of images. The change from the divisor sums at $p$
multiplies the ratio by
\[
 \frac{\sigma(p^{5-j})\sigma(p^4)}
      {\sigma(p^5)\sigma(p^{4-j})},\qquad 1\le j\le4.
\]
Its $g_p$-adic valuation is two for $j=1$ and one otherwise. Indeed
$\sigma(p^4)=11g_p$, and for $q\le p$ prime and $a\in\{0,1,2,3,5\}$
every prime factor of $\sigma(q^a)$ is at most $p^2+p+1<g_p$ by
factorization. For another changed base $q$, $\sigma(q^4)=11g_q$ is
also prime to $g_p$. The ratio therefore changes. Complementation pairs
the $\binom{m}{m/2}$ distinct choices without fixed points.
\end{proof}

The Mersenne construction \cite[Example 7]{NP} produces even inputs.
Here one can exclude any finite set of primes. Let $B(N)$ count primitive
pairs $a<b\le N$. Jandhyala
\cite[Theorem 1]{Jandhyala} gives $B(N)\le N^{4/17+o(1)}$ by bounding
the larger class of pairs with no equal positive exponent at any prime.

\begin{corollary}\label{cor:pairs}
If $g(X)\gg X/(\log X)^{60}$ for all sufficiently large $X$, then
\[
 B(N)\gg\frac{N^{1/124}}{(\log N)^{120}} .
\]
The same estimate holds if both inputs are required to be coprime to
any fixed positive integer.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:count} we may select $m\gg X/(\log X)^{60}$
successful parameters at most $X$ with disjoint prime supports, after
discarding a fixed initial interval. For each unordered pair $\{s,t\}$
of these parameters, apply the proof of Corollary~\ref{cor:primitive}
with two parameters. This gives the primitive pair
$\{U_sV_t,V_sU_t\}$. Its two supports together recover $\{s,t\}$,
so there are $\binom m2$ different pairs. Since both $U$ and $V$
have degree $124$, both inputs are at most $C X^{248}$ for a fixed
$C>0$. Take $X=\lfloor(N/C)^{1/248}\rfloor$. Excluding a finite
set of primes costs only a longer initial interval.
\end{proof}

\appendix
\section{Finite data and verification}\label{app:checks}
\small

The $824$ digits of $w_0$ are listed in order. The modulus $M$ has $1136$ digits.
\begin{center}
\begin{minipage}{0.97\linewidth}
\footnotesize
\begin{verbatim}
25844758 19699143 78870320 40664648 37936667 02878767 79135597 70458985 86384917
80359486 04650802 64338896 04143805 06455166 83432454 59557579 24882412 77671163
72660958 94599710 91787725 92874889 22594429 07547515 03435953 83810970 02795058
57865340 19796529 48354174 45270316 69518615 65043307 67546579 24218220 81671596
34223571 32471352 27504798 26403348 83846054 04054259 16995200 60789002 61341386
37833147 92321231 34713515 19371865 29988267 25658619 57319136 87944799 93187673
22626983 86240269 24863736 50129986 80478901 46001944 27179995 97901033 16594665
82434917 92406766 10696236 34729239 69718395 19502801 40195611 24364070 45897872
19484508 74065026 50701071 17119644 87560167 19405529 05274320 06930990 69574343
86156359 82475022 25973659 04223059 00881317 83821277 73084692 13235208 91236153
25278537 39084609 43001694 17083591 59715294 55892753 18383004 49280646 23974421
42063608 93711921 00064867 11747675
\end{verbatim}
\end{minipage}
\end{center}
For each primitive numerator $n_i$, use the following prime $\ell_i$ in
the candidate order of Section~\ref{sec:local}.
\[
\begin{array}{ll}
L_0&3,3,19,7,7,5,11,5,5,5,5,5,3,3\\
L_1&3,3,17,7,7,5,7,5,5,5,5,5,3,3\\
P_1,Q_1,\ldots,P_8,Q_8&11,11,11,11,3,3,3,3,11,7,11,7,13,13,13,13\\
P_9,Q_9,\ldots,P_{16},Q_{16}&5,5,5,5,5,5,5,5,3,3,3,3,3,3,3,3
\end{array}
\]
Check Proposition~\ref{prop:local} as follows.
\begin{enumerate}
\item Expand the formulas in $w$, or recover each $N_i$ from its values
at $0,1,\ldots,8$ by interpolation. Divide the coefficient vector by
its positive gcd $h_i$. The resulting vectors are pairwise distinct and
$D_i\bmod h_i=0$ in every row.
\item Reduce $n_i$ modulo $\ell_i$ and check that the leading coefficient
survives. With $r_0=X$, compute $r_j=r_{j-1}^{\ell_i}\bmod n_i$ over
$\mathbb F_{\ell_i}$ for $1\le j\le\lfloor\deg(n_i)/2\rfloor$.
All $92$ monic gcds $\gcd(n_i,r_j-X)$ are $1$. A reducible row would
have an irreducible factor of degree $j$ in this range, dividing
$X^{\ell_i^j}-X$.
\item Evaluate $N_i(w_0)$ by Horner's rule. Integer division by $D_i$
has remainder zero and the gcd of the quotient with $M$ is one in
each of the sixty rows. This verifies \eqref{eq:units} without factoring $M$.
\end{enumerate}

The \href{https://github.com/spiderduckpig/erdos-1060-conditional/tree/8829d4a16aa9fd48f28613baf6e3573de33366e1}{exact arithmetic certificate}
also checks \eqref{eq:rho} by substituting the formal prime-power formulas,
clearing denominators and testing $w=0,\ldots,248$. Both sides have
degree at most $248$, so these tests suffice. No primality assertion is
made at the test points.

The \href{https://github.com/spiderduckpig/erdos-1060-lean/tree/d2d6ae887e6930d9115d6980ce1487f8b807c705}{Lean development}
proves Theorem~\ref{thm:main}, including the finite checks and the
negations of both \href{https://github.com/google-deepmind/formal-conjectures/blob/6fbb54f24ccc2e64dcfaffc28c58950e377110d2/FormalConjectures/ErdosProblems/1060.lean}{Formal Conjectures statements}
under the quantitative hypotheses. It writes $w=x+256$ to give
nonnegative coefficients. After clearing denominators it verifies the
identity by a single evaluation at $x=2^{5500}$ and proves that every
coefficient fits in one base-$2^{5500}$ digit. The
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/51866056662}{mechanical verification}
covers the main theorem. The two corollaries on primitive pairs are separate arguments.

\end{document}